\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\fg}{\mathfrak{g}}

\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\disc}{disc}

\DeclareMathOperator{\diag}{diag}

\begin{document}

\title[Mumford--Tate discriminants and unlikely intersections]{Mumford--Tate discriminants and unlikely intersections on curves in Shimura varieties of Hodge type}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{December 7, 2026}
\hypersetup{pdftitle={Mumford–Tate discriminants and unlikely intersections on curves in Shimura varieties of Hodge type},pdfauthor={Manvir Jaswal},pdfkeywords={Zilber–Pink conjecture, unlikely intersections, Mumford–Tate groups, Shimura varieties, heights, Bruhat–Tits buildings}}

\begin{abstract}
For a principally polarized abelian variety over $\overline{\mathbb{Q}}$, we call the absolute value of the discriminant of the trace form on the integral Lie algebra of its Mumford--Tate group its Mumford--Tate discriminant. We bound it polynomially in the degree of the moduli point and the Faltings height, with constants depending only on the dimension and with no condition on the endomorphism ring. On a curve that is Hodge generic in a special subvariety $S$ of $\mathcal{A}_g$, the points on special subvarieties of codimension at least two in $S$ with Mumford--Tate discriminant at most $T$ number $O(T^\varepsilon)$. So for such a curve over $\overline{\mathbb{Q}}$ the Zilber--Pink conjecture is equivalent to a bound, polynomial in the degree, for the heights of its points on special subvarieties of codimension at least two in $S$. With Daw and Orr's height bound, a Hodge generic curve over $\overline{\mathbb{Q}}$ in $\mathcal{A}_g$, $g\ge3$, whose Baily--Borel closure meets the zero-dimensional boundary stratum has only finitely many points with endomorphism ring larger than $\mathbb{Z}$. The bound for the discriminant comes from a point of the Bruhat--Tits building of the Mumford--Tate group fixed by Galois.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

Let $\cA_g$ be the moduli space of principally polarized abelian varieties of dimension $g$, and for $s\in\cA_g(\C)$ let $A_s$ be the abelian variety that $s$ represents. Special subvarieties of $\cA_g$ and of other Shimura varieties are as in Pink \cite[\S1]{Pin05}, and the special closure $\langle s\rangle$ of $s$ is the smallest special subvariety containing it. For an irreducible curve $C\subset\cA_g$ contained in no proper special subvariety, that is, Hodge generic, the Zilber--Pink conjecture predicts that only finitely many points $s\in C$ have $\langle s\rangle$ of codimension at least $2$ \cite[Conj.~1.3]{Pin05}. The strategy of Pila and Zannier \cite{PZ08} turns the Galois conjugates of an algebraic point $s\in C$ into rational points of small height on a definable set, too many for the Pila--Wilkie theorem \cite{PW06} once $[\Q(s):\Q]$ is large. It needs two estimates polynomial in $[\Q(s):\Q]$: for the height of $s$, and for the size of integral data that parametrize $\langle s\rangle$.

The second estimate is where the arithmetic of $A_s$ enters, since $\langle s\rangle$ is determined by the Mumford--Tate group $\MT(A_s)$. When $\MT(A_s)$ is cut out by $\End(A_s)$, the data can be read from the endomorphisms, whose size Masser and W\"ustholz bound polynomially in $[\Q(s):\Q]$ and the stable Faltings height $h_F(A_s)$ \cite[\S4, Prop.]{MW94}. In general $\MT(A_s)$ is cut out by Hodge classes of higher degree, which neither isogenies nor endomorphisms of powers of $A_s$ detect. For Mumford's abelian fourfolds $\End(A_s)=\Z$, so $\End(A_s^n)=M_n(\Z)$, while the Hodge group is the image in $\GL_8$ of a $\Q$-form of $\SL_2^3$ \cite[\S4]{Mum69}.

We measure $\MT(A_s)$ by its integral Lie algebra. Let $\Lambda_s=H_1(A_s,\Z)$ and
\[
L_s=\Lie\MT(A_s)\cap\End(\Lambda_s).
\]
The trace form $(X,Y)\mapsto\Tr(XY)$ is integral on $L_s$, and it is nondegenerate, as $\MT(A_s)$ is reductive and acts faithfully and semisimply on $\Lambda_s\otimes\Q$. We call the positive integer
\begin{equation}\label{eq:delta}
\Delta(s)=\bigl|\disc(L_s,\Tr)\bigr|
\end{equation}
the \emph{Mumford--Tate discriminant} of $s$. It depends only on $\langle s\rangle$: if $\langle s'\rangle=\langle s\rangle$, parallel transport along a path in $\langle s\rangle$ carries $\Lambda_s$ to $\Lambda_{s'}$ and $\MT(A_s)$ to $\MT(A_{s'})$, both being the generic Mumford--Tate group of $\langle s\rangle$. By the proof of \cref{lem:W}, $\Delta(s)$ is the square of the covolume of $L_s$ for the Hodge metric at any lift of $s$, just as $|\disc\End(A_s)|$ for the trace on $\Lambda_s$ is the square of its covolume for a Rosati metric \cite[\S1.2 and p.~75]{GR23}.

For $g=1$, $\Delta(s)=1$ if $A_s$ has no complex multiplication, and $\Delta(s)=|\disc\End(A_s)|$ if it has. Let $E,E'$ be elliptic curves without complex multiplication joined by a cyclic isogeny $f$ of degree $N$, and let $s$ be the point of $E\times E'$. Then $\MT(A_s)=\{(g,f_*gf_*^{-1})\}\cong\GL_2$ \cite[(1.2), (2.1)]{MZ99}; in bases of $H_1(E,\Z)$ and $H_1(E',\Z)$ in which $f_*=\varphi=\diag(N,1)$, $L_s=\{(X,\varphi X\varphi^{-1}):X\in\mathcal O_0(N)\}$ with $\mathcal O_0(N)=\bigl\{\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)\in M_2(\Z):N\mid c\bigr\}$ the Eichler order of level $N$, $\Tr=2\tr$ on it, and $\Delta(s)=2^4N^2=16N^2$. So at a point of the modular curve $\Phi_N=0$ in $Y(1)^2$ that is not a CM point, $\Delta$ is $16$ times the square of the complexity $N$ that Habegger and Pila use there \cite[\S5.2]{HP12}.

\begin{theorem}\label{thm:main}
For every $g\ge1$ there are $c,\kappa>0$ such that every $s\in\cA_g(\Qbar)$ satisfies
\[
\Delta(s)\le c\,\bigl([\Q(s):\Q]\max(1,h_F(A_s))\bigr)^{\kappa}.
\]
\end{theorem}

So the second estimate follows from the first at every point of $\cA_g$, and on a Hodge generic curve over $\Qbar$ the Zilber--Pink conjecture is equivalent to the first for the points $s$ with $\langle s\rangle$ of codimension at least $2$ (\cref{cor:equiv}). The proof of \cref{thm:main} gives $\kappa=4g^2(g+5)(2g^2+g+1)$ but shows only that $c$ exists, and no finiteness statement in this paper is effective. There is no condition on $\End(A_s)$: the bound holds at Mumford's points and at points where $A_s$ is not simple.

The proof reads $\MT(A_s)$ through Galois. Over an extension of $\Q(s)$ of degree bounded in terms of $g$, the $\ell$-adic Galois image lies in $\MT(A_s)(\Q_\ell)$, by Deligne's theorem on absolute Hodge classes, so for $\ell$ large in terms of $g$ it fixes the barycenter of a facet of the Bruhat--Tits building of $\MT(A_s)$ over a tamely ramified splitting field. After a further tame extension $E$ of bounded ramification this point is a hyperspecial vertex, whose integral Lie algebra is self-dual at large primes. At most primes that Lie algebra is $L_s\otimes\mathcal O_E$, and one isogeny treats the others (\cref{sec:steps}).

For simple $A_s$, Daw and Orr \cite[Thm.~1.2, Prop.~7.1]{DO23} and Bhatta \cite[Thms.~1.8, 3.7]{Bhatta} bound the parameter of the smallest special subvariety of PEL type containing $s$ by a power of $|\disc\End(A_s)|$, which the estimates of Masser and W\"ustholz bound by a power of $[\Q(s):\Q]\max(1,h_F(A_s))$. Urbanik did the same for points defined by their central Hodge idempotents, through the degree of a splitting isogeny \cite[Lemma~7.25, Prop.~7.27]{UrbDuke}. \Cref{thm:main} does this second step for $\Lie\MT(A_s)$, at every point. On a single geometric hybrid orbit, Richard and Yafaev proved that the degree of a point and the height of its natural parameter are polynomially equivalent \cite[Thm.~6.2]{RY26}. Their bound uses no height but holds on one orbit, and \cref{thm:main} uses $h_F(A_s)$ but holds on all of $\cA_g$. After this paper was written we learned that Baldi, Binyamini, Daw and Urbanik \cite[Thm.~1.5]{BBDU} independently obtained a similar bound; their paper appeared on arXiv shortly before the first version of this one. Their bound is for the discriminant of the lattice of integral Hodge tensors in a fixed tensor construction, and they use it to study likely intersections in $\cA_g$.

\subsection{Counting by the discriminant}\label{sec:intro-count}

Let $S\subset\cA_g$ be a special subvariety, possibly $\cA_g$ itself. It is the image of a component of a Shimura variety of Hodge type for the generic Mumford--Tate group $H$ on $S$, and its special subvarieties are those of $\cA_g$ contained in it. Let $C\subset S$ be an irreducible algebraic curve over $\C$ contained in no proper special subvariety of $S$, that is, Hodge generic in $S$. By Andr\'e's theorem \cite[\S5, Thm.~1]{And92}, the connected algebraic monodromy group $G$ of the abelian scheme over $C$ is normal in the derived group of $H$. Accordingly, after a finite cover, $S$ maps finitely to $S_1\times S_2$ and $C$ to $S_1\times\{x_2\}$, where $S_1$ and $S_2$ are Shimura varieties of the image of $G$ in the adjoint group of $H$ and of the product of the other $\Q$-simple factors, and $x_2$ is Hodge generic in $S_2$ (\cref{sec:product}). The points of $C$ that the Zilber--Pink conjecture concerns are those with $\dim\langle s\rangle\le\dim S-2$, and the Mumford--Tate discriminant counts them.

\begin{theorem}\label{thm:count}
Let $S\subset\cA_g$ be a special subvariety and $C\subset S$ an irreducible algebraic curve over $\C$ contained in no proper special subvariety of $S$. For every $\varepsilon>0$ there is $c>0$ such that for every $T\ge1$,
\[
\#\bigl\{s\in C(\C):\dim\langle s\rangle\le\dim S-2,\ \Delta(s)\le T\bigr\}\le c\,T^{\varepsilon}.
\]
\end{theorem}

No height of $s$ enters. Let $C$ be defined over a number field $K$, and let $h$ be a Weil height on $C(\Qbar)$ attached to an ample line bundle on the closure of $C$ in the Baily--Borel compactification of $\cA_g$. Any two such heights are bounded by affine functions of each other.

\begin{corollary}\label{cor:equiv}
Let $S$ and $C$ be as in \cref{thm:count}, with $C$ defined over a number field $K$ and $h$ as above, and let $\Sigma\subset C(\Qbar)$ be a $\Gal(\Qbar/K)$-stable set of points $s$ with $\dim\langle s\rangle\le\dim S-2$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:finite} $\Sigma$ is finite.
\item\label{it:height} There are $c,\kappa>0$ such that $h(s)\le c\,[K(s):K]^{\kappa}$ for all $s\in\Sigma$.
\item\label{it:disc} There are $c,\kappa>0$ such that $\Delta(s)\le c\,[K(s):K]^{\kappa}$ for all $s\in\Sigma$.
\end{enumerate}
In particular, for all $c,\kappa>0$ only finitely many $s\in C(\Qbar)$ have $\dim\langle s\rangle\le\dim S-2$ and $h(s)\le c\,[K(s):K]^{\kappa}$.
\end{corollary}

Here \labelcref{it:disc}$\Rightarrow$\labelcref{it:finite} is \cref{thm:count} applied to the conjugates of a point, and \labelcref{it:height}$\Rightarrow$\labelcref{it:disc} is \cref{thm:main}, as $h_F(A_s)\le c\max(1,h(s))$ on $C$. The points $s$ with $\dim\langle s\rangle\le\dim S-2$ are those for which $\{s\}$ is optimal in $C$ in the sense of \cite[Def.~2.5]{HP16}; for $\Sigma$ the set of all of them, \labelcref{it:disc} is the large Galois orbits hypothesis \cite[Def.~8.1]{HP16}, \cite[Conj.~11.1]{DR18} for $C$, with $\Delta$ as the complexity of $\langle s\rangle$. Galois conjugation maps special subvarieties to special subvarieties \cite[Cor.~5.3]{OrrGal}, so on $C$ the Zilber--Pink conjecture is equivalent to a bound, polynomial in the degree, for the height or for the Mumford--Tate discriminant of the points with $\dim\langle s\rangle\le\dim S-2$, CM points included.

When $\dim S_1\le2$, only finitely many $s\in C$ have $\dim\langle s\rangle\le\dim S-2$, so \labelcref{it:finite}--\labelcref{it:disc} hold for every $\Sigma$. If $\dim S_1=1$ there are none, as the image of $\langle s\rangle$ in $S_2$ is a special subvariety containing $x_2$, hence all of $S_2$. If $\dim S_1=2$, each such $\{s\}$ is optimal in $C$ in the sense of \cite[Def.~3.2]{DR18}, and $C$ has codimension one in $S_1\times\{x_2\}$, a weakly special subvariety that is Hodge generic in $S$; Richard and Yafaev proved that such a curve has only finitely many optimal subvarieties \cite[Cor.~1.5]{RY26}.

Urbanik proved a count of the same kind for an integral polarized variation of Hodge structure on any smooth quasi-projective complex variety whose generic Mumford--Tate group has $\Q$-simple adjoint group. With $Q$ the form that the polarization induces on tensors, the isolated atypical special subvarieties of period dimension zero defined atypically by a period domain that is defined by an integral tensor $t$ of degree at most $r$ with $Q(t,t)\le q$ have total degree $O(q^{\varepsilon})$, for every $r$ and every $\varepsilon>0$ \cite[Thm.~1.10]{Urb25}. His measure of a point is $Q(t,t)$ for such a tensor, and ours is $\Delta(s)$. He assumes the adjoint group $\Q$-simple, which fails for products such as $Y(1)^3\subset\cA_3$, where \cref{thm:count} holds: the assumption enters his proof only in the step that applies the Ax--Schanuel theorem \cite[Rem.~3.3]{Urb25}, and on a curve our count needs neither, as Andr\'e's theorem gives the Zariski closure of a lift of $C$ (\cref{sec:product}). His theorem allows bases of any dimension, and ours is for curves in every $S$ of Hodge type. The period domain of every point $s$ of $\cA_g$ is defined, in the sense of \cite[Def.~1.9]{Urb25}, by an integral tensor $t$ of degree at most $R(g)$ with $Q(t,t)\le c\,\Delta(s)^{\kappa}$, where $R(g)$, $c$ and $\kappa$ depend only on $g$ (\cref{lem:U1}); so when the adjoint group of $H$ is $\Q$-simple, as for $S=\cA_g$, \cref{thm:count}, and with it \labelcref{it:disc}$\Rightarrow$\labelcref{it:finite}, also follows from his theorem (\cref{sec:U1}).

\subsection{A special coordinate}\label{sec:intro-cmh}

Keep $S$ and $C$ as above. After a finite cover of $S$, which changes none of the statements below, each $\Q$-simple factor of the adjoint group of $H$ gives a projection $S\to S_w$ to the corresponding Shimura variety.

\begin{theorem}\label{thm:cmh}
Let $S\subset\cA_g$ be a special subvariety and $C\subset S$ an irreducible curve over $\Qbar$ contained in no proper special subvariety of $S$. Let $S\to S_w$ be the projection to the Shimura variety of a $\Q$-simple factor of the adjoint group of the generic Mumford--Tate group on $S$, and assume that the image of $C$ in $S_w$ is not a point. Then only finitely many points $s\in C$ have special image in $S_w$ and lie on a special subvariety of $S$ of codimension at least $2$.
\end{theorem}

When $\dim S_w\ge2$, \cref{thm:cmh} follows from the Andr\'e--Oort conjecture, proved by Pila, Shankar and Tsimerman \cite[Thm.~1.1]{PST}, with no condition on codimension: the image of $C$ in $S_w$ is a curve contained in no proper special subvariety, so it is not special and contains only finitely many special points. The case that needs the codimension is $\dim S_w=1$, a modular or Shimura curve that the image of $C$ covers up to finitely many points and whose special points are dense. For $S=Y(1)^n$, \cref{thm:cmh} is Habegger and Pila's theorem \cite[Thm.~2]{HP12}, since their special subvarieties that are not strongly special are those with a constant coordinate, necessarily a CM point. When $\dim S_1\le2$ it is contained in the finiteness noted after \cref{cor:equiv}. None of these covers $S=Y(1)\times\cA_2\subset\cA_3$, with $S_w=Y(1)$ and a curve $C$ whose projections to both factors are not constant: then $\dim S_w=1$, $S\ne Y(1)^n$ and $S_1=S$ has dimension $4$. Writing $A_s=E_s\times B_s$, \cref{thm:cmh} says that only finitely many $s\in C$ have $E_s$ with complex multiplication and $B_s$ on a proper special subvariety of $\cA_2$, such as a Humbert surface.

\subsection{Extra endomorphisms}\label{sec:intro-mult}

By \cref{cor:equiv}, for $g\ge3$ and $S=\cA_g$ every polynomial bound for the heights of the points of $C$ with $\End(A_s)\ne\Z$ becomes a finiteness statement: such a point lies on a proper special subvariety of PEL type, so $\dim\langle s\rangle\le\dim\cA_g-g+1\le\dim\cA_g-2$ \cite[Prop.~1.7(ii)]{DO23}, and the set of these points is $\Gal(\Qbar/K)$-stable. On curves whose closure meets the zero-dimensional stratum of the boundary, Daw and Orr bounded the heights of these points polynomially in the degree \cite[Thm.~6.5]{DOlgo}, which gives the following.

\needspace{4\baselineskip}
\begin{corollary}\label{cor:mult}
Let $g\ge3$ and let $C\subset\cA_g$ be an irreducible curve over $\Qbar$ contained in no proper special subvariety of $\cA_g$, whose closure in the Baily--Borel compactification of $\cA_g$ meets the zero-dimensional stratum of the boundary. Then only finitely many $s\in C(\Qbar)$ have $\End(A_s)\neq\Z$.
\end{corollary}

For $A_s$ simple this is due to Daw and Orr when $\End(A_s)\otimes\Q$ is a totally real field or a quaternion algebra of type II \cite[Cor.~1.3]{DOlgo}, and to Bhatta in general \cite[Cor.~1.6]{Bhatta}; for $A_s$ with two non-isogenous simple isogeny factors it follows from \cite[Thm.~6.5]{DOlgo} with Urbanik's \cite[Prop.~7.27]{UrbDuke}, and for $A_s$ isogenous to $B^n$, with $B$ simple and $n\ge2$, from our earlier paper, with no condition on the closure of $C$ \cite[Thm.~1.2, Lemma~7.6]{JasAg}. For $g=3$ it also follows from Bhatta's theorem with Papas's, that for odd $g$ a smooth Hodge generic curve in the Torelli locus whose closure meets the zero-dimensional stratum has only finitely many points with non-simple Jacobian \cite[Thm.~1.1]{PapTorelli}, as $C$ is such a curve outside finitely many points. \Cref{cor:mult} reaches all these points at once through \cref{cor:equiv}, with no bound for the parameters of special subvarieties of PEL type, which Daw and Orr's argument needs besides their height bound \cite[\S1.A]{DOlgo}. With Papas's height bound \cite[Thm.~1.2]{Pap24} in place of Daw and Orr's, \cref{cor:equiv} gives the finiteness of all points strongly exceptional in his sense \cite[Def.~7.1]{Pap24} on curves $C\subset\cA_g$ over $\Qbar$, $g\ge3$, contained in no proper special subvariety, whose closure meets the stratum $\cA_{g-h}$ of the boundary for some $h\ge2$ (\cref{sec:consequences}). He proved this for those with $A_s$ simple of type I or II \cite[Thm.~1.4]{Pap24}.

\subsection{The proofs}\label{sec:steps}

\emph{\Cref{thm:main}.} A prime $\ell$ is bad if it is at most a bound $\ell_0(g)$, divides the discriminant of $\End(A_s)$, or is one at which $A_s[\ell]$ is not semisimple with commutant $\End(A_s)\otimes\F_\ell$. Gaudron and R\'emond's bounds for the discriminants of the $\ell$-adic Galois algebras and for the covolume of $\End(A_s)$ bound the product of the bad primes. At a good prime the Tate module is, up to an element commuting with $\MT(A_s)$, the only Galois-stable lattice. So it agrees, up to such an element, with the lattice spanned by the Galois translates of an integral lattice at the hyperspecial vertex, whose Lie algebra is self-dual and preserves it; hence $L_s\otimes\Z_\ell$ is self-dual (\cref{lem:vertex,lem:H,lem:Hprime}). At the bad primes above $\ell_0(g)$ the vectors of that lattice fixed by the Galois group of the tame extension, and at the others the stabilizers of facets, give lattices of bounded discriminant exponent (\cref{lem:claim4}), which one isogeny reaches at once. By Gaudron and R\'emond's isogeny theorem an isogeny back has polynomially bounded degree, and the composite, an endomorphism, commutes with $\MT(A_s)$ and so keeps the Lie lattices.

\emph{\Cref{thm:count}.} For a lift of $s$ to a fixed fundamental set in the Siegel space, the Pl\"ucker coordinates of $L_s$ in its frame are integers bounded by $c\,\Delta(s)$, with no height of $s$ involved (\cref{lem:W}). So the points counted give rational points of height at most $c\,T$ on finitely many definable sets, and Habegger and Pila's counting theorem leaves only arcs of Lie algebras whose Hodge flags sweep out a lift of $C$. As $\dim\langle s\rangle\le\dim S-2$, such an arc sweeps out at most $\dim S_1-1$ dimensions, one less than the Zariski closure of a lift of $C$.

\emph{\Cref{thm:cmh}.} At a point with special image $s_w$, the height bound of Pila, Shankar and Tsimerman and the Galois bound of Binyamini, Schmidt and Yafaev make the height of $s_w$, and so that of the point, polynomial in its degree. \Cref{cor:equiv} then applies.

\Cref{sec:discriminant} sets up $\Delta$, the heights and the classes of points; \cref{sec:endZ,sec:every} prove \cref{thm:main}, \cref{sec:count} proves \cref{thm:count,cor:equiv,cor:mult}, \cref{sec:cmh} proves \cref{thm:cmh}, and \cref{sec:U1} proves \cref{lem:U1}.

\section{The Mumford--Tate discriminant}\label{sec:discriminant}

This section fixes the notation for $\Delta$, splits it into local factors, and collects three facts used throughout: the Mumford--Tate groups in a given genus fall into finitely many conjugacy classes over $\C$ and over each $\Q_\ell$, the Faltings height is bounded by a height on the curve, and Galois conjugation preserves the dimension of the special closure. \Cref{sec:product} sets up the product decomposition of \cref{sec:intro-count}.

\subsection{The trace form}\label{sec:trace}
For $s\in\cA_g(\C)$ let $\Lambda_s=H_1(A_s,\Z)$ with its principal polarization $\psi_s$, $V_s=\Lambda_s\otimes\Q$ and $M_s=\MT(A_s)\subset\GL(V_s)$. The group $M_s$ is connected and reductive, contains the scalars, and lies in the group of symplectic similitudes of $\psi_s$. We write $n=2g$, $m=\dim M_s$, and $\Tr$ for the trace on $V_s$, or on $V_s$ after any extension of scalars. Recall that $L_s=\Lie M_s\cap\End(\Lambda_s)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:trace}
The trace form $B(X,Y)=\Tr(XY)$ is nondegenerate on $\Lie M_s$ and takes integral values on $L_s$. So $\Delta(s)$ is a positive integer.
\end{lemma}

\begin{proof}
Integrality is clear, as $L_s\subset\End(\Lambda_s)$. Over $\C$, the derived algebra of $\Lie M_s$ is semisimple, acts faithfully, and preserves with trace zero each weight space $V_\chi$ of the identity component $\mathbf D$ of the center, so $B$ is the orthogonal sum of its restriction to the derived algebra, nondegenerate by Cartan's criterion, and of $B(\lambda,\mu)=\sum_\chi\dim V_\chi\,\langle\chi,\lambda\rangle\langle\chi,\mu\rangle$ on $\Lie\mathbf D\otimes\C=X_*(\mathbf D)\otimes\C$, which is positive definite on $X_*(\mathbf D)\otimes\Q$ because the weights $\chi$ span $X^*(\mathbf D)\otimes\Q$.
\end{proof}

\subsection{Local factors}\label{sec:local-factors}
Let $\ell$ be a prime, $V_\ell=V_s\otimes\Q_\ell$, and $\fg=\Lie M_s\otimes\Q_\ell$. For a $\Z_\ell$-lattice $T\subset V_\ell$ put
\[
L_T=\fg\cap\End(T),\qquad L_T^\#=\{X\in\fg:\Tr(XL_T)\subset\Z_\ell\},\qquad v(T)=\operatorname{length}_{\Z_\ell}(L_T^\#/L_T).
\]
Then $L_T\subset L_T^\#$, $v(T)$ is the exponent of $\ell$ in the discriminant of $(L_T,B)$, and $L_T$ depends only on the homothety class of $T$. As $L_s$ is saturated in $\End(\Lambda_s)$, $L_s\otimes\Z_\ell=L_{\Lambda_s\otimes\Z_\ell}$, so
\begin{equation}\label{eq:local}
\Delta(s)=\prod_\ell\ell^{\,v(\Lambda_s\otimes\Z_\ell)}.
\end{equation}

\begin{lemma}\label{lem:compare}
Let $T,T'\subset V_\ell$ be lattices with $\ell^aT\subset T'\subset T$. Then $v(T)\le v(T')+2am$. If $u\in\GL(V_\ell)$ commutes with $M_s$, then $L_{uT}=L_T$ and $v(uT)=v(T)$.
\end{lemma}

\begin{proof}
If $X\in L_{T'}$ then $\ell^aXT\subset XT'\subset T'\subset T$, so $\ell^aL_{T'}\subset L_T\cap L_{T'}\subset L_{T'}$, and $[L_{T'}:L_T\cap L_{T'}]\le\ell^{am}$. Discriminants of lattices in one space change by the square of the index, so $v(T)\le v(L_T\cap L_{T'})=v(T')+2\log_\ell[L_{T'}:L_T\cap L_{T'}]\le v(T')+2am$, where $v$ of a lattice in $\fg$ means the exponent of its discriminant. If $u$ commutes with $M_s$, then $u^{-1}Xu=X$ for $X\in\fg$, so $XuT\subset uT$ exactly when $XT\subset T$.
\end{proof}

\subsection{Finitely many groups}\label{sec:types}

\begin{lemma}\label{lem:types}
Fix $g$. The pairs $(V_s\otimes\C,M_s\otimes\C)$, $s\in\cA_g(\C)$, fall into finitely many classes under $\Sp(V_s\otimes\C,\psi_s)\cong\Sp_{2g}(\C)$. For each prime $\ell$, the subgroups $M_s\otimes\Q_\ell$ of $\GL(V_\ell)\cong\GL_n(\Q_\ell)$ fall into finitely many $\GL_n(\Q_\ell)$-conjugacy classes.
\end{lemma}

\begin{proof}
By Deligne's theorem \cite[Thm.~4.14, Prop.~4.15]{Voi}, the groups $M_{s,\C}$ fall into finitely many $\GL_n(\C)$-conjugacy classes; for $\Sp_{2g}(\C)$-classes see \cite[Lemma~7.12]{UrbDuke}.

Over $\Q_\ell$: by the first statement there are $s_1,\dots,s_r$ such that every $M_s\otimes\C$ is conjugate under $\GL_n(\C)$ to some $M_{s_i}\otimes\C$. The transporter of $M_{s_i}$ to $M_s$ in $\GL_n$ is a variety over $\Q$ with a complex point, so it has a $\Qbar$-point; fixing $\Qbar\subset\overline{\Q}_\ell$, every $M_s\otimes\Q_\ell$ is conjugate over $\overline{\Q}_\ell$ to one of the groups $M_{s_i}\otimes\Q_\ell$, which are defined over $\Q_\ell$. Fix one of them, $M_0$, with normalizer $N$ in $\GL_{n,\Q_\ell}$. If $M\subset\GL_{n,\Q_\ell}$ is defined over $\Q_\ell$ and $M=hM_0h^{-1}$ with $h\in\GL_n(\overline{\Q}_\ell)$, then $\sigma\mapsto h^{-1}\sigma(h)$ is a continuous cocycle of $\Gal(\overline{\Q}_\ell/\Q_\ell)$ in $N(\overline{\Q}_\ell)$, whose class does not depend on $h$. If $M'=h'M_0h'^{-1}$ gives a cohomologous cocycle, $h'^{-1}\sigma(h')=z^{-1}h^{-1}\sigma(h)\sigma(z)$ with $z\in N(\overline{\Q}_\ell)$, then $h'z^{-1}h^{-1}$ is fixed by Galois, so lies in $\GL_n(\Q_\ell)$, and it conjugates $M$ to $M'$. So these $\GL_n(\Q_\ell)$-classes inject into $H^1(\Q_\ell,N)$, which is finite \cite[Thm.~6.1]{BS64}.
\end{proof}

In particular the Lie algebras $\Lie M_s\otimes\C\subset\End(V_s\otimes\C)$ fall into finitely many $\Sp_{2g}(\C)$-classes.

\subsection{Heights}\label{sec:heights}
For a number field $k$ and an abelian variety $A$ over $k$, $h_F(A)$ is the stable Faltings height, in Faltings's normalization \cite{Fal83}. A point $s\in\cA_g(\Qbar)$ has a representative over a number field $k$ with $[k:\Q(s)]\le|\Sp_{2g}(\F_3)|$, the field of definition of a lift to level $3$, and $h_F(A_s)$ depends only on $s$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:heights}
Let $C\subset\cA_g$ be an irreducible curve over a number field $K$ and $h$ as in \cref{sec:intro-count}. There is $c$ such that $h_F(A_s)\le c\max(1,h(s))$ for all $s\in C(\Qbar)$.
\end{lemma}

\begin{proof}
Let $\bar C$ be the smooth projective model of the normalization of $C$. The pullback of an ample line bundle on the Baily--Borel closure is ample on $\bar C$, so we may take $h$ to be a height on $\bar C$. Pass to a level cover of $\cA_g$ carrying a symmetric theta structure of fixed even level $r$, and to a component $C'$ of the preimage of $C$, with smooth projective model $\bar C'\to\bar C$. The theta-null map embeds this level cover in a projective space, and its restriction to $C'$ extends to $\bar C'$. Pulling back $\mathcal O(1)$ gives a line bundle of degree at most a multiple of the degree of the pullback of an ample divisor of $\bar C$, so the theta height satisfies $h_\Theta(A_{s'})\le a\,h(s)+b$ for $s'\in C'$ over $s$. Pazuki's comparison \cite[Cor.~1.3]{Paz12} bounds $h_F$ by $2h_\Theta$ plus a multiple of $\log(\max(1,h_\Theta)+2)$, which gives the lemma.
\end{proof}

\subsection{Galois conjugates}\label{sec:conjugates}
Let $S\subset\cA_g$ be special and defined over a number field $K$. For $\sigma\in\Gal(\Qbar/K)$ and $s\in S(\Qbar)$, $\sigma(\langle s\rangle)$ is a special subvariety \cite[Cor.~5.3]{OrrGal} containing $\sigma(s)$, so $\dim\langle\sigma(s)\rangle\le\dim\langle s\rangle$, and applying this to $\sigma^{-1}$ gives equality. Likewise $\sigma$ maps special points to special points \cite[Thm.~5.1]{OrrGal}.

\subsection{The product decomposition}\label{sec:product}
Let $S$, $H$, $C$ and $G$ be as in \cref{sec:intro-count}, with $S$ a connected component of a Shimura variety for $(H,X_H)$ at a neat level. As $G$ is normal in the derived group of $H$ \cite[\S5, Thm.~1]{And92}, the adjoint group splits as $H^{\rm ad}=H_1\times H_2$, where $H_1$ is the image of $G$, and after replacing the level by a smaller one and $S$ and $C$ by components of their preimages, which changes neither $\Delta$ nor the special closures, $S$ maps finitely to $S_1\times S_2$ with $S_i$ a Shimura variety of $H_i$. The monodromy of $C$ has finite image in $H_2$, so a lift of $C$ to the domain of $S_2$ factors through a finite cover of $C$; a bounded holomorphic map from such a curve extends over its punctures and is constant. So the image of $C$ in $S_2$ is a point $x_2$, and $x_2$ is Hodge generic in $S_2$, since otherwise $C$ would lie in the preimage of $S_1\times\langle x_2\rangle$. We write $n_i=\dim S_i$, so $\dim S=n_1+n_2$, and we identify $S$ with its image when this is harmless.

Let $X_H^+\subset\check X_H$ be the domain and its compact dual, $\check X_H=\check X_1\times\check X_2$, and let $\tilde C$ be a connected component of the preimage of the smooth locus of $C$ in $X_H^+$. Its second coordinate is a single point $\tilde x_2$. Its first coordinates contain the orbit of a point under the monodromy group of $C$, which is Zariski dense in $G$, and $G(\C)$ acts transitively on $\check X_1$. So the Zariski closure of $\tilde C$ in $\check X_H$ is
\begin{equation}\label{eq:W}
W=\check X_1\times\{\tilde x_2\},\qquad\dim W=n_1.
\end{equation}

\section{Points with endomorphism ring \texorpdfstring{$\Z$}{Z}}\label{sec:endZ}

In this section $\End(A_{s,\Qbar})=\Z$. We prove \cref{thm:main} for such points in four steps: the Galois image (\cref{sec:galois}), the bad primes (\cref{sec:bad}), the good primes (\cref{sec:building}) and one isogeny (\cref{sec:isogeny}); \cref{sec:every} explains what changes when the endomorphism ring is larger.

\subsection{The Galois image}\label{sec:galois}
Let $s\in\cA_g(\Qbar)$, $d=[\Q(s):\Q]$, and let $A$ over $k$ represent $s$ as in \cref{sec:heights}. Fix $k\subset\C$, identify $T_\ell A$ with $T_\ell=\Lambda_s\otimes\Z_\ell$ by the comparison isomorphism, and write $M=M_s$, $V_\ell=V_s\otimes\Q_\ell$. Let $k_1\supset k$ be Serre's field of connected monodromy, the smallest extension over which the image of Galois in the $\ell$-adic monodromy group lies in its identity component. It does not depend on $\ell$ and $[k_1:k]$ is bounded in terms of $g$ \cite[Prop.~2.1]{Zyw}. The identity component lies in $M_{\Q_\ell}$, by Deligne's theorem that Hodge classes on abelian varieties are absolutely Hodge \cite[Thm.~2.11]{Del82}, \cite[Prop.~2.11]{Zyw}. So the image $\Gamma_\ell$ of $\Gal(\bar k/k_1)$ in $\GL(T_\ell)$ satisfies
\[
\Gamma_\ell\subset M(\Q_\ell)\cap\GL(T_\ell)\qquad\text{for every }\ell,
\]
and $[k_1:\Q]\le c(g)\,d$. Here and below $c(g)$ denotes constants depending only on $g$, not always the same. By Faltings's theorems \cite[Satz~3, Satz~4]{Fal83}, $V_\ell$ is a semisimple $\Gamma_\ell$-module and $\End_{k'}(A)\otimes\Z_\ell=\End_{\Gamma'}(T_\ell)$ for every finite extension $k'\supset k_1$, with $\Gamma'$ the image of $\Gal(\bar k/k')$. As $\Gamma'$ is open in $\Gamma_\ell$, whose Zariski closure is connected, both have the same commutant; so every endomorphism of $A_{\Qbar}$ is defined over $k_1$, and $\Q_\ell[\Gamma_\ell]$ is the commutant of $\End(A_{\Qbar})\otimes\Q_\ell$ in $\End(V_\ell)$. When $\End(A_{\Qbar})=\Z$, the $\Z_\ell$-algebra $\Z_\ell[\Gamma_\ell]$ is therefore an order of finite index in $\End(T_\ell)$.

\subsection{Bad primes}\label{sec:bad}
We call $\ell$ bad if $\ell\le\ell_0(g)$, with $\ell_0(g)$ as in \cref{lem:vertex} below, or $A[\ell]=T_\ell/\ell T_\ell$ is not an absolutely irreducible $\F_\ell[\Gamma_\ell]$-module. Gaudron and R\'emond bound
\[
\prod_\ell\disc\bigl(\Z_\ell[\Gamma_\ell]\bigr)\le\Xi(A/k_1)^2,\qquad \Xi(A/k_1)=\bigl((7g)^{8g^2}[k_1:\Q]\max(1,\log[k_1:\Q],h_F(A))\bigr)^{2g^2},
\]
where the discriminant of a $\Z_\ell$-order is the power of $\ell$ given by its trace form \cite[Thm.~1.9(5)]{GR23}. If $A[\ell]$ is not absolutely irreducible, the image $\F_\ell[\Gamma_\ell]$ of $\Z_\ell[\Gamma_\ell]$ in $\End(A[\ell])$ is a proper subalgebra by Burnside's theorem, so $\Z_\ell[\Gamma_\ell]$ has index at least $\ell$ in $\End(T_\ell)$, and its discriminant, which is the square of that index times the discriminant of $\End(T_\ell)$, is divisible by $\ell^2$. Hence
\begin{equation}\label{eq:bad}
\prod_{\ell\text{ bad}}\ell\le c(g)\,\Xi(A/k_1)\le c(g)\,\bigl(d\max(1,h_F(A))\bigr)^{c(g)}.
\end{equation}

\subsection{The building}\label{sec:building}
Let $\ell$ be a prime and $\Gamma\subset M(\Q_\ell)$ a compact subgroup with $\Gamma T_\ell=T_\ell$. For a finite extension $E/\Q_\ell$, with the valuation $v$ normalized by $v(\ell)=1$, let $\mathcal B(M,E)$ be the reduced Bruhat--Tits building of $M_E$, on which $M(E)$ acts by polysimplicial isometries. If $E/\Q_\ell$ is Galois, so does $\Gal(E/\Q_\ell)$, compatibly with its action on $M(E)$, and there is a unique system of injections $\mathcal B(M,E)\to\mathcal B(M,E')$, for $E\subset E'$ both Galois over $\Q_\ell$, that are covariant for $M(E)$, affine on apartments, with image fixed by $\Gal(E'/E)$, and compatible in towers \cite[\S2.6]{Tit79}; by uniqueness they are equivariant for $\Gal(E'/\Q_\ell)$. For $x\in\mathcal B(M,E)$ and $r\in\R$ let $\fg_{E,x,r}\subset\fg_E=\Lie M\otimes E$ be the lattices of Moy and Prasad \cite{MP94}, \cite[\S3.3]{MP96}, with the index $r$ measured by $v$; they are defined on the enlarged building and depend only on the image of a point in $\mathcal B(M,E)$. We use two facts.
\begin{enumerate}[label=\textup{(F\arabic*)},ref=\textup{(F\arabic*)}]
\item\label{F:split} Suppose $M_E$ is split, $\mathbf T\subset M_E$ is a split maximal torus whose apartment contains $x$, and $(X_\alpha)$ is a Chevalley system with origin $o$. Then $\fg_{E,x,r}=\mathfrak t_r\oplus\bigoplus_\alpha\{aX_\alpha:v(a)\ge r-\alpha(x-o)\}$ with $\mathfrak t_r=X_*(\mathbf T)\otimes\{a:v(a)\ge r\}$ \cite[\S2.4, (5)]{Fin21a}.
\item\label{F:normal} $\operatorname{Ad}(g)\fg_{E,x,r}=\fg_{E,gx,r}$ for $g\in M(E)$ \cite[Prop.~2.2(a)]{AR00}, and, by transport of structure, $\sigma(\fg_{E,x,r})=\fg_{E,\sigma x,r}$ for $\sigma\in\Gal(E/\Q_\ell)$.
\end{enumerate}

\begin{lemma}\label{lem:vertex}
There is $\ell_0(g)\ge2g$ with the following property. Let $s\in\cA_g(\C)$, $\ell>\ell_0(g)$, $\Gamma$ as above and $E_1/\Q_\ell$ a finite unramified extension. There are a tamely ramified finite Galois extension $E/\Q_\ell$ containing $E_1$, with group $\Theta$, an $\mathcal O_E$-lattice $\mathfrak h\subset\fg_E$ and an $\mathcal O_E$-lattice $\Lambda_E\subset V_\ell\otimes E$ such that:
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{it:hdual} $\mathfrak h$ is stable under $\operatorname{Ad}(\Gamma)$ and $\Theta$, and $\{X\in\fg_E:\Tr(X\mathfrak h)\subset\mathcal O_E\}=\mathfrak h$;
\item\label{it:Sstable} $\Lambda_E$ is stable under $\Gamma$, $\Theta$ and $\mathfrak h$.
\end{enumerate}
\end{lemma}

\begin{proof}
A maximal torus of $M_{\Q_\ell}$ splits over a Galois extension whose group embeds in $\GL(X^*)$, $X^*$ its character lattice of rank at most $n$, and finite subgroups of $\GL_n(\Z)$ have order bounded in terms of $n$. So $M_{\Q_\ell}$ splits over a Galois extension $E_0$ of degree at most $c(n)$, tame for $\ell>c(n)$; let $e_0$ be its ramification index. The actions of $\Gamma\subset M(\Q_\ell)$ and of $\Gal(E_0/\Q_\ell)$ on $\mathcal B(M,E_0)$ commute and have finite orbits, as stabilizers of points in $M(E_0)$ are open. So the group they generate fixes a point \cite[Prop.~3.2.4]{BT72}, hence stabilizes the facet containing it and fixes its barycenter $b$.

Choose a split maximal torus $\mathbf T\subset M_{E_0}$ whose apartment contains $b$, let $\Phi$ be the roots of $M_{E_0}$ with respect to $\mathbf T$, and choose a Chevalley system $(X_\alpha)$ with origin $o$ in that apartment. The walls of the apartment are the zero sets of the functions $\alpha(\cdot-o)+c$ with $\alpha\in\Phi$ and $c\in e_0^{-1}\Z$ \cite[\S2.3]{Fin21a}. A vertex $y$ of the apartment lies on walls whose gradients span $\Q\Phi$, so the numbers $e_0\alpha(y-o)$, $\alpha\in\Phi$, are rational with denominators bounded in terms of $\Phi$, and $b$ is the average of at most $2^n$ vertices. So there is $N_0$, bounded in terms of $\Phi$, with $e_0N_0\alpha(b-o)\in\Z$ for all $\alpha$. If $N'$ is the exponent of the torsion subgroup of $X^*(\mathbf T)/\Z\Phi$ and $N=N_0N'$, the form $\alpha\mapsto e_0N\alpha(b-o)$ on $\Z\Phi$ extends to an integral form on $X^*(\mathbf T)$, that is, to some $\lambda\in X_*(\mathbf T)$. By \cref{lem:types} the root data are finitely many, so $e_0N\le c(g)$. For $\ell>c(g)$ let $E$ be the compositum of $E_0$, $E_1$ and $\Q_\ell(\zeta_{e_0N},\varpi)$ with $\varpi^{e_0N}=\ell$, tame as $\ell\nmid e_0N$, and put $t=\lambda(\varpi)^{-1}\in\mathbf T(E)$. Regard $b$ as a point of $\mathcal B(M,E)$; as $E/E_0$ is tame, the apartment of $\mathbf T$ in $\mathcal B(M,E_0)$ is the intersection of $\mathcal B(M,E_0)$ with the apartment of $\mathbf T$ in $\mathcal B(M,E)$ \cite[\S2.6.1]{Tit79}, and the injection is the identity on it, with $o$ fixed, so $\alpha(b-o)$ has the same meaning over $E$. As $\operatorname{Ad}(t)X_\alpha=\alpha(t)X_\alpha$ with $v(\alpha(t))=-\alpha(b-o)$, \labelcref{F:split} at $o$ and at $b$ gives
\[
\mathfrak h:=\fg_{E,b,0}=\operatorname{Ad}(t)\Bigl(X_*(\mathbf T)\otimes\mathcal O_E\oplus\bigoplus_\alpha\mathcal O_EX_\alpha\Bigr).
\]
So $b$ is the image $t\cdot o$ of the origin of the Chevalley system, as the two points have the same values under the roots, and $b$ is a hyperspecial vertex of $\mathcal B(M,E)$. As $\Gamma$ and $\Theta$ fix $b$, they preserve $\mathfrak h$ by \labelcref{F:normal}. As $B$ is invariant, its Gram determinant on $\mathfrak h$ is that on $X_*(\mathbf T)\oplus\bigoplus_\alpha\Z X_\alpha$, namely $\pm\det(B|X_*(\mathbf T))\prod_{\alpha>0}B(X_\alpha,X_{-\alpha})^2$. Computed on the split form over $\Q$, these are nonzero rational numbers, by \cref{lem:trace}, that depend only on the complex type of $(M,V_s)$; by \cref{lem:types} they run over a finite set, and we take $\ell_0(g)\ge\max(c(n),c(g),2g)$ larger than every prime dividing one of their numerators or denominators. This proves \labelcref{it:hdual}.

The split group $M_{E_0}$ acts on $V_\ell\otimes E_0$ through a sum of irreducible representations of highest weight, which are defined over $\Q$, so by Chevalley's theorem \cite[Rem.~4.4.5(a), Prop.~4.5.2]{Geck} $V_\ell\otimes E_0$ has a basis of weight vectors for $\mathbf T$ on which every $X_\alpha$ acts by an integral matrix. Its $\mathcal O_E$-span $L_0$ is stable under $X_*(\mathbf T)$, which acts on weight vectors by integers, and under the $X_\alpha$, so $tL_0$ is stable under $\mathfrak h$. Let $\Lambda_E$ be the $\mathcal O_E$-span of the lattices $\gamma\sigma(tL_0)$, $\gamma\in\Gamma$, $\sigma\in\Theta$. It is a lattice, as $\Gamma$ is compact, and it is stable under $\Gamma$ and $\Theta$, whose actions on $V_\ell\otimes E$ commute. Each $\gamma\sigma(tL_0)$ is stable under $\operatorname{Ad}(\gamma)\sigma(\mathfrak h)=\mathfrak h$, which proves \labelcref{it:Sstable}.
\end{proof}

The next lemma is the local statement. For $\ell$ large in terms of $A$, the Zariski closure of $\Gamma_\ell$ in $\GL(T_\ell)$ is a reductive group scheme over $\Z_\ell$, by a result of Barker presented in \cite[proof of Thm.~3.2]{LP95}. Zywina made the bound on $\ell$ polynomial in the degree, the Faltings height and the norm of an auxiliary prime \cite[Thm.~1.2(c)]{Zyw}. \Cref{lem:H} concerns $M$ itself rather than the Galois image, needs nothing at $\ell$ beyond $\ell>\ell_0(g)$ and the absolute irreducibility of $A[\ell]$, and the primes where it does not apply have product bounded by \eqref{eq:bad}.

\begin{lemma}\label{lem:H}
Let $\ell>\ell_0(g)$, let $E$, $\mathfrak h$ and $\Lambda_E$ be as in \cref{lem:vertex}, and put $T_E=T_\ell\otimes\mathcal O_E$. Suppose that every $\Gamma$-stable $\mathcal O_E$-lattice in $V_\ell\otimes E$ is $uT_E$ for some $u\in\GL(V_\ell\otimes E)$ commuting with $M$. Then $L_{T_\ell}\otimes\mathcal O_E=\mathfrak h$ and $v(T_\ell)=0$. The hypothesis holds if $T_\ell/\ell T_\ell$ is an absolutely irreducible $\F_\ell[\Gamma]$-module.
\end{lemma}

\begin{proof}
By hypothesis $\Lambda_E=uT_E$. As $u$ commutes with $\fg$, $\fg_E\cap\End(\Lambda_E)=\fg_E\cap\End(T_E)=L_{T_\ell}\otimes\mathcal O_E$. This lattice contains $\mathfrak h$ by \cref{lem:vertex}\labelcref{it:Sstable}, and $B$ is integral on it. With ${}^\#$ the $\mathcal O_E$-dual for $B$, \cref{lem:vertex}\labelcref{it:hdual} gives
\[
\mathfrak h\subset L_{T_\ell}\otimes\mathcal O_E\subset(L_{T_\ell}\otimes\mathcal O_E)^\#\subset\mathfrak h^\#=\mathfrak h,
\]
so all are equal and $v(T_\ell)=0$. If $T_\ell/\ell T_\ell$ is absolutely irreducible, so is $T_E/\varpi_ET_E=(T_\ell/\ell T_\ell)\otimes\kappa_E$, $\varpi_E$ a uniformizer and $\kappa_E$ the residue field. A $\Gamma$-stable lattice $T'$, scaled so that $T'\subset T_E$ and $T'\not\subset\varpi_ET_E$, has nonzero $\Gamma$-stable image in $T_E/\varpi_ET_E$, hence all of it, and $T'=T_E$ by Nakayama's lemma.
\end{proof}

\begin{lemma}\label{lem:claim4}
For every prime $\ell$ there is a $\Gamma$-stable lattice $T'\subset V_\ell$ with $v(T')\le m$ if $\ell>\ell_0(g)$, and $v(T')\le e(g,\ell)$ if $\ell\le\ell_0(g)$, where $e(g,\ell)$ depends only on $g$ and $\ell$.
\end{lemma}

\begin{proof}
Let $\ell>\ell_0(g)$, and $E$, $\Theta$, $\mathfrak h$, $\Lambda_E$ as in \cref{lem:vertex}. Then $T'=\Lambda_E^\Theta=\Lambda_E\cap V_\ell$ is a $\Gamma$-stable lattice. An element of $\mathfrak h^\Theta=\mathfrak h\cap\fg$ preserves $\Lambda_E$ and commutes with $\Theta$, so $\mathfrak h^\Theta\subset L_{T'}$. Let $X\in L_{T'}^\#$, $Y\in\mathfrak h$ and $a\in\mathcal O_E$. As $\mathfrak h$ is a $\Theta$-stable $\mathcal O_E$-module, $\Tr_{E/\Q_\ell}(aY)\in\mathfrak h^\Theta$, so $\Tr_{E/\Q_\ell}(aB(X,Y))=B(X,\Tr_{E/\Q_\ell}(aY))\in\Z_\ell$. Hence $B(X,Y)$ lies in the inverse different $\varpi_E^{1-e_E}\mathcal O_E$, the different of the tame extension $E/\Q_\ell$ of ramification index $e_E$ being $\varpi_E^{e_E-1}\mathcal O_E$. By \cref{lem:vertex}\labelcref{it:hdual}, $X\in\varpi_E^{1-e_E}\mathfrak h$, so $\ell X\in\varpi_E\mathfrak h\cap\fg\subset\mathfrak h^\Theta$. Thus $\mathfrak h^\Theta\subset L_{T'}\subset L_{T'}^\#\subset\ell^{-1}\mathfrak h^\Theta$, and $v(T')\le m$.

Let $\ell\le\ell_0(g)$. By \cref{lem:types} there are finitely many groups $M_1,\dots,M_p\subset\GL_{n,\Q_\ell}$ such that $M_{\Q_\ell}=yM_iy^{-1}$ for some $i$ and $y\in\GL_n(\Q_\ell)$. Each $M_i(\Q_\ell)$ has finitely many orbits of facets in its reduced building. For a representative $F$ of each orbit, fix a lattice $T_{i,F}$ stable under the compact group $K_F$ of elements of $M_i(\Q_\ell)$ that stabilize $F$ and whose characters all have valuation zero. The compact group $y^{-1}\Gamma y$ fixes a point of the building of $M_i$ \cite[Prop.~3.2.4]{BT72}, so it stabilizes the facet containing it, which is $zF$ for some $z\in M_i(\Q_\ell)$ and some representative $F$, and it lies in $zK_Fz^{-1}$. Then $T'=yzT_{i,F}$ is $\Gamma$-stable, and $v(T')$, computed for $M_{\Q_\ell}=(yz)M_i(yz)^{-1}$, equals the value of $v(T_{i,F})$ computed for $M_i$. These values are finitely many.
\end{proof}

\subsection{One isogeny}\label{sec:isogeny}
We now prove \cref{thm:main} when $\End(A_{\Qbar})=\Z$. For each bad $\ell$ let $T'_\ell$ be the lattice of \cref{lem:claim4} for $\Gamma=\Gamma_\ell$, scaled so that $T_\ell\subset T'_\ell$; for the other $\ell$ put $T'_\ell=T_\ell$. The finite group $\bigoplus_\ell T'_\ell/T_\ell\subset A(\bar k)$ is stable under $\Gal(\bar k/k_1)$, so the quotient $\varphi\colon A\to A'$ by it is an isogeny over $k_1$, and $\varphi$ identifies $T_\ell A'$ with $T'_\ell$. By the isogeny theorem of Gaudron and R\'emond there is an isogeny $\psi\colon A'\to A$ over $k_1$ with $\deg\psi\le\Xi(A/k_1)^2$ \cite[Thm.~1.9(1)]{GR23}. The composite $u=\psi\varphi$ is an endomorphism of $A$, here an integer, and on $V_\ell$ the map $\psi$ is $u\circ\varphi^{-1}$; so $uT'_\ell=\psi(T_\ell A')$ has index $\ell^{a_\ell}$ in $T_\ell$, where $\ell^{a_\ell}$ is the $\ell$-part of $\deg\psi$. By \cref{lem:compare},
\[
v(T_\ell)\le v(uT'_\ell)+2ma_\ell=v(T'_\ell)+2ma_\ell.
\]
For good $\ell$, $v(T_\ell)=0$ by \cref{lem:vertex,lem:H}. Summing over the bad primes with \cref{lem:claim4} and \eqref{eq:local},
\[
\log\Delta(s)\le\sum_{\ell\le\ell_0(g)}e(g,\ell)\log\ell+m\log\prod_{\ell\text{ bad}}\ell+2m\log\deg\psi.
\]
By \eqref{eq:bad}, $[k_1:\Q]\le c(g)d$ and $h_F(A)=h_F(A_s)$, the right-hand side is at most $c(g)+c(g)\log(d\max(1,h_F(A)))$, which is \cref{thm:main} for these points.

\section{The general case}\label{sec:every}

We now drop the condition on the endomorphism ring. Three steps of \cref{sec:endZ} change: the bad primes include those dividing a discriminant of $\End(A_{\Qbar})$, the uniqueness of Galois-stable lattices in \cref{lem:H} is proved on the isotypic blocks, and the isogeny $A\to A$ of \cref{sec:isogeny} is an endomorphism rather than an integer. \Cref{lem:vertex,lem:claim4}, the first statement of \cref{lem:H} and the commutant statement of \cref{sec:galois} did not use the endomorphism ring.

Keep the notation of \cref{sec:galois}, and let $\mathcal O=\End(A_{\Qbar})$, all of whose elements are defined over $k_1$, and $D=\mathcal O\otimes\Q$, the commutant of $M$ in $\End(V_s)$. By \cref{sec:galois}, $\Z_\ell[\Gamma_\ell]$ is an order of finite index in $\End_{\mathcal O}(T_\ell)$, the commutant of $\mathcal O_\ell=\mathcal O\otimes\Z_\ell$ in $\End(T_\ell)$.

\subsection{Bad primes}\label{sec:bad-every}
Let $\disc(\mathcal O)$ be the absolute value of the determinant of $(\Tr(\phi_i\phi_j))$ for a $\Z$-basis $(\phi_i)$ of $\mathcal O$, with $\Tr$ the trace on $V_s$. It is the square of the covolume of $\mathcal O$ for a Rosati metric \cite[\S1.2 and p.~75]{GR23}, so Gaudron and R\'emond's bound for that covolume gives
\begin{equation}\label{eq:discO}
\disc(\mathcal O)\le\Xi(A/k_1)^g
\end{equation}
\cite[Thm.~1.9(3)]{GR23}. If $\ell\nmid\disc(\mathcal O)$, the trace form is perfect on $\mathcal O_\ell$; the Jacobson radical of $\mathcal O/\ell\mathcal O$ consists of elements $x$ with $xy$ nilpotent on $A[\ell]$ for all $y$, so it lies in the kernel of the trace form modulo $\ell$, and $\mathcal O/\ell\mathcal O$ is semisimple. Over the ring of integers $\mathcal O_E$ of an unramified extension $E/\Q_\ell$ whose residue field splits it, lifting matrix units gives $\mathcal O\otimes\mathcal O_E\cong\prod_jM_{n_j}(\mathcal O_E)$.

We now call $\ell$ bad if $\ell\le\ell_0(g)$, or $\ell\mid\disc(\mathcal O)$, or $\Z_\ell[\Gamma_\ell]\ne\End_{\mathcal O}(T_\ell)$. For a bad prime of the last kind the index is at least $\ell$, and, as in \cref{sec:bad}, $\ell^2$ divides $\disc(\Z_\ell[\Gamma_\ell])$. By \cite[Thm.~1.9(5)]{GR23} the bad primes of the last kind have product at most $\Xi(A/k_1)$, and by \eqref{eq:discO} those dividing $\disc(\mathcal O)$ have product at most $\Xi(A/k_1)^g$; so \eqref{eq:bad} holds with $\Xi(A/k_1)^{g+1}$ in place of $\Xi(A/k_1)$, and its right-hand side is unchanged. At a good prime $\ell$, the image of $\Z_\ell[\Gamma_\ell]$ in $\End(A[\ell])$ is the commutant of $\mathcal O/\ell\mathcal O$, a semisimple algebra, so $A[\ell]$ is a semisimple $\Gamma_\ell$-module whose commutant is $\mathcal O/\ell\mathcal O$. For $\mathcal O=\Z$ this is absolute irreducibility, and as $\disc(\Z)=2g\le\ell_0(g)$, the two definitions of bad primes agree.

\enlargethispage{2\baselineskip}
\subsection{The local lemma}\label{sec:H-every}

\begin{lemma}\label{lem:Hprime}
Let $\ell$ be good. Then $v(T_\ell)=0$.
\end{lemma}

\begin{proof}
Apply \cref{lem:vertex} with $\Gamma=\Gamma_\ell$ and $E_1$ an unramified extension whose residue field splits $\mathcal O/\ell\mathcal O$, so that $\mathcal O\otimes\mathcal O_E\cong\prod_jM_{n_j}(\mathcal O_E)$, with central idempotents $e_j$, and Morita equivalence gives $e_jT_E=\mathcal O_E^{n_j}\otimes U_j$ with $\mathcal O\otimes\mathcal O_E$ acting on the first factors. As $\ell$ is good, the $\mathcal O_E$-span of $\Gamma$ is $\End_{\mathcal O}(T_\ell)\otimes\mathcal O_E=\prod_j1\otimes\End(U_j)$. A $\Gamma$-stable $\mathcal O_E$-lattice $T'$ is a module over it, so $T'=\bigoplus_je_jT'$ and, by Morita equivalence, $e_jT'=W_j\otimes U_j$ for an $\mathcal O_E$-lattice $W_j\subset E^{n_j}$. With $w_j\in\GL_{n_j}(E)$ such that $w_j\mathcal O_E^{n_j}=W_j$, $T'=uT_E$ for $u=(w_j)\in(D\otimes E)^\times$, which commutes with $M$. So \cref{lem:H} applies.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.1}}\label{sec:proof-main}
Choose the lattices $T'_\ell$ by \cref{lem:claim4} at the bad primes, which now include the large primes dividing $\disc(\mathcal O)$; that lemma needs no condition on $A[\ell]$. Form $\varphi\colon A\to A'$ and $\psi\colon A'\to A$ as in \cref{sec:isogeny}. Now $u=\psi\varphi$ lies in $\mathcal O$ and is invertible in $D$, so it commutes with $M$, and \cref{lem:compare} gives $v(T_\ell)\le v(T'_\ell)+2ma_\ell$ as before. With \cref{lem:Hprime} at the good primes, the sum of \cref{sec:isogeny}, where now $\prod_{\ell\text{ bad}}\ell\le c(g)\,\Xi(A/k_1)^{g+1}$ and $\deg\psi\le\Xi(A/k_1)^2$, gives $\log\Delta(s)\le c(g)+m(g+5)\log\Xi(A/k_1)$. As $\max(1,\log[k_1:\Q])\le[k_1:\Q]\le c(g)d$, we have $\Xi(A/k_1)\le c(g)\bigl(d\max(1,h_F(A))\bigr)^{4g^2}$, and $m\le\dim\GSp_{2g}=2g^2+g+1$. This proves \cref{thm:main}, with $\kappa=4g^2(g+5)(2g^2+g+1)$.

\section{Counting by the discriminant}\label{sec:count}

The count follows the strategy of Habegger and Pila \cite{HP16} in the form of Daw and Ren \cite[Thm.~14.2]{DR18}. The parameter of $\langle s\rangle$ is the Lie algebra $L_s$, a point of a Grassmannian of height at most $c\,\Delta(s)$ (\cref{lem:W}). As in Urbanik's proof of \cite[Thm.~1.10]{Urb25}, which runs over the period domains defining the points one type at a time, the parameters are the Lie algebras of the Mumford--Tate groups of the points themselves, one $\Sp_{2g}(\C)$-class at a time.

\subsection{The parameter}\label{sec:parameter}
Let $V_\Z=\Z^{2g}$ with the standard symplectic form $\psi$ and basis $e_1,\dots,e_g,f_g,\dots,f_1$, indexed by $1,\dots,2g$, so that $e_i$ and $f_i$ have indices $i$ and $\bar\imath=2g+1-i$. A point $\tau$ of the Siegel space $\mathcal H_g$ gives a Hodge structure on $V_\Z$, and we identify $(\Lambda_s,\psi_s)$ with $(V_\Z,\psi)$ for $s$ the image of $\tau$; we call this the frame of $\tau$. Let $\tau_0$ be the point fixed by $K_\infty=\Sp_{2g}(\R)\cap O(2g)$. The Hodge metric at $\tau=\gamma\tau_0$, $\gamma\in\Sp_{2g}(\R)$, is $\langle v,w\rangle_\tau=\langle\gamma^{-1}v,\gamma^{-1}w\rangle$, with $\langle\,,\rangle$ the standard inner product; on $\End(V_\R)$ it is $\langle X,Y\rangle_\tau=\Tr(XY^*)$, where ${}^*$ is the adjoint for $\langle\,,\rangle_\tau$, and on $\wedge^m\End(V_\R)$ it is the induced metric. The matrix units $E_{kl}$ are orthonormal at $\tau_0$, and so are their wedges $E_I=E_{k_1l_1}\wedge\dots\wedge E_{k_ml_m}$, $I$ running over the $m$-element sets of index pairs. Let $\rho=\wedge^m\operatorname{Ad}$. A Siegel set $\mathfrak S\subset\Sp_{2g}(\R)$ consists of the $\gamma=\omega\alpha\theta$ with $\omega$ in a compact set of upper unitriangular matrices, $\alpha=\diag(\alpha_1,\dots,\alpha_{2g})$ with $\alpha_i/\alpha_j\ge c_0>0$ for $i\le j$ and $\alpha_{\bar\imath}=\alpha_i^{-1}$, and $\theta\in K_\infty$.

\begin{lemma}\label{lem:W}
Let $\mathfrak F=\bigcup_k\delta_k\mathfrak S\tau_0$ be a finite union of translates of a Siegel set by elements $\delta_k\in\Sp_{2g}(\Z)$. There is $c$ such that for every $\tau\in\mathfrak F$, with $s$ its image in $\cA_g$, the wedge $u=b_1\wedge\dots\wedge b_m$ of a $\Z$-basis of $L_s$, in the frame of $\tau$, has coordinates $u_I$ in the basis $(E_I)$ that are integers of absolute value at most $c\,\Delta(s)$.
\end{lemma}

\begin{proof}
A change of frame by $\delta_k$ multiplies $u$ by the integral matrix $\rho(\delta_k)$, so we may take $\tau=\gamma\tau_0$ with $\gamma=\omega\alpha\theta\in\mathfrak S$. The coordinates of $u$ are integers since the $b_i$ are integral.

\emph{Norm.} Let $J=h_\tau(i)\in M_s(\R)$ be the complex structure. For $X\in\Lie M_s$ the adjoint is $X^*=J^{-1}X^\psi J$, where $X^\psi=-X+\lambda(X)$ is the adjoint for $\psi$, $\lambda$ the multiplier; it lies in $\Lie M_s$, which contains the scalars, and conjugation by $J$ preserves $\Lie M_s\otimes\R$. So ${}^*$ is an involution of $\Lie M_s\otimes\R$; its matrix $P$ in the basis $(b_i)$ has $\det P=\pm1$, and $(\Tr(b_ib_j^*))=(\Tr(b_ib_k))P$. Hence
\[
\|u\|_\tau^2=\det\bigl(\Tr(b_ib_j^*)\bigr)=\bigl|\det\bigl(\Tr(b_ib_j)\bigr)\bigr|=\Delta(s).
\]

\emph{Invariance.} As $M_s$ is connected and reductive, $\det(\operatorname{Ad}g|\Lie M_s)=1$ for $g\in M_s$: it is a character trivial on the derived group and on the center. So $\rho(J)u=u$.

\emph{Siegel estimate.} Put $R=\Delta(s)^{1/2}$, $x=\rho(\omega)^{-1}u$ and $y=\rho(\alpha)^{-1}x$. Then $\rho(\gamma)^{-1}u=\rho(\theta)^{-1}y$, and as $\rho(\theta)$ is orthogonal, $\|y\|=\|u\|_\tau=R$, so $|y_I|\le R$. The matrix $\rho(\alpha)$ is diagonal with eigenvalue $a_I=\prod_{E_{kl}\in I}\alpha_k/\alpha_l$ on $E_I$, so $|x_I|\le Ra_I$. For $\omega$ upper unitriangular, $\operatorname{Ad}(\omega)^{\pm1}E_{kl}$ is a combination of the $E_{k'l'}$ with $k'\le k$ and $l'\ge l$, whose weights satisfy $\alpha_{k'}/\alpha_{l'}\ge c_0^2\alpha_k/\alpha_l$; so $\rho(\omega)^{\pm1}$ maps $E_J$ to a bounded combination of the $E_I$ with $a_I\ge c_0^{2m}a_J$. Therefore $|u_I|\le c_1Ra_I$, and as $u$ is integral, $u_I=0$ when $a_I<1/(c_1R)$. Applying $\rho(\omega)^{-1}$, $x_I=0$ when $a_I<c_2/R$, with $c_2=c_0^{2m}/c_1$.

\emph{Symmetry.} The vector $\rho(\gamma)^{-1}u$ is fixed by $\rho(J_0)$, $J_0=\gamma^{-1}J\gamma$ the complex structure of $\tau_0$, which commutes with $\theta$; so $\rho(J_0)y=y$. Now $J_0$ exchanges $e_i$ and $f_i$ up to sign, so $\rho(J_0)$ maps each $E_I$ to $\pm E_{\bar I}$, where $\bar I$ replaces each pair $(k,l)$ by $(\bar k,\bar l)$, and $a_{\bar I}=a_I^{-1}$. Hence $|y_I|=|y_{\bar I}|$. If $a_I>R/c_2$, then $a_{\bar I}<c_2/R$, so $x_{\bar I}=0$, $y_{\bar I}=0$, $y_I=0$ and $x_I=0$.

So every nonzero $x_I$ has $a_I\le R/c_2$ and $|x_I|\le Ra_I\le R^2/c_2$, and $u=\rho(\omega)x$ has coordinates of absolute value at most $c\,R^2=c\,\Delta(s)$.
\end{proof}

\Cref{lem:W} is the Siegel-set bound \cite[Lemma~7.1]{JasAg} for integral endomorphisms commuting with the Hodge structure, run on the top exterior power of $L_s$. The vector $u$ is an integral Hodge vector of $\wedge^m\End(V_\Z)$, on which the form induced by $\psi$ takes the value $\pm\Delta(s)$; so Urbanik's bound for integral Hodge vectors in Siegel sets \cite[Lemma~2.2]{Urb25}, applied to $u$, bounds its coordinates by a power of $\Delta(s)$, and so does Daw and Orr's bound for reduced integral vectors \cite[Thm.~1.1]{DO22}, applied to $\wedge^m\operatorname{Ad}$. Either would serve in \cref{sec:proof-count,sec:U1}; the proof above gives the exponent one.

\subsection{Pairs}\label{sec:pairs}
By \cref{lem:types} the algebras $\Lie M_s\otimes\C\subset\End(V_\C)$ fall into finitely many $\Sp_{2g}(\C)$-classes. Fix a class and a member $\mathfrak m_0$, and let $P_0\subset\GL(V_\C)$ be the connected group with Lie algebra $\mathfrak m_0$. The elements $Z\in\mathfrak m_0\cap\mathfrak{sp}(V_\C)$ with $Z^2=\frac14$ fall into finitely many $P_0(\C)$-orbits: such $Z$ is semisimple, so conjugate into a fixed Cartan subalgebra, on which it is determined by the values $\pm\frac12$ of the weights of $V_\C$. Let $O'_1,\dots,O'_J$ be the $\Sp_{2g}(\C)$-orbits of the pairs $(\mathfrak m_0,Z_j)$, for representatives $Z_j$, and $O$ the orbit of $\mathfrak m_0$ in the Grassmannian. For $Z$ as above, $F(Z)=\ker(Z-\frac12)$ is Lagrangian, a point of the compact dual $\check X_g$ of $\mathcal H_g$. For $\mathfrak m'\in O$ let
\[
\Lambda_j(\mathfrak m')=\{F(Z):(\mathfrak m',Z)\in O'_j\}.
\]
It is a finite union of orbits of the connected group $P'$ with Lie algebra $\mathfrak m'$, each closed, as its stabilizers contain a parabolic subgroup of $P'$, and all of one dimension $\delta_j$, as the pairs in $O'_j$ are conjugate.

For $s$ the image of $\tau\in\mathcal H_g$, let $\mathfrak m_\tau=\Lie M_s\otimes\C$ and let $Z_\tau$ act by $\frac12$ on the Hodge filtration $F_\tau$ and by $-\frac12$ on its complex conjugate. It is the derivative of the Hodge cocharacter shifted by a scalar, so $Z_\tau\in\mathfrak m_\tau$, and when $\mathfrak m_\tau\in O$ the pair $(\mathfrak m_\tau,Z_\tau)$ lies in some $O'_j$. The domain of $\langle s\rangle$ through $\tau$ is open in $M_s(\C)F_\tau$, so $\dim\langle s\rangle=\delta_j$.

\subsection{The count}\label{sec:proof-count}

\begin{proposition}\label{prop:count}
Let $S$ and $C$ be as in \cref{thm:count}, and fix an $\Sp_{2g}(\C)$-class of Lie algebras $\Lie M_s\otimes\C$. For every $\varepsilon>0$ there is $c$ such that for every $T\ge1$ at most $c\,T^\varepsilon$ points $s\in C(\C)$ of that class have $\dim\langle s\rangle\le\dim S-2$ and $\Delta(s)\le T$.
\end{proposition}

\Cref{thm:count} follows, as there are finitely many classes.

\begin{proof}
Keep the notation of \cref{sec:product,sec:pairs}. Fix $N\ge3$ and replace $\cA_g$ by the fine moduli space $\cA_{g,N}=\Gamma(N)\backslash\mathcal H_g$, and $S$, $C$ by components of their preimages; this changes neither $\Delta$ nor special closures, and multiplies the count by a bounded factor. Discard the finitely many singular points of $C$. A fundamental set for $\Gamma(N)$ is a finite union $\mathfrak F$ of $\Sp_{2g}(\Z)$-translates of $\mathfrak S\tau_0$ for a semialgebraic Siegel set $\mathfrak S$, and the uniformization restricted to $\mathfrak F$ is definable in $\R_{\rm an,exp}$ \cite[Thm.~4.1]{KUY16}, as is the level-one map on a neighborhood of Siegel's fundamental set \cite[Thm.~8.3]{PS13}. So the part $\mathcal Y$ of the preimage of $C$ in $\mathfrak F$ is definable and has finitely many connected components $\mathcal Y_1,\dots,\mathcal Y_p$. Each lies in a connected component $\tilde C_i$ of the preimage of $C$ in $\mathcal H_g$, and $\tilde C_i=\gamma_i\tilde C$ for some $\gamma_i\in\Sp_{2g}(\Z)$ and the component $\tilde C$ of \cref{sec:product}. In the frames of the points of $\tilde C_i$ the generic Mumford--Tate group of $S$ is $H^{(i)}=\gamma_iH\gamma_i^{-1}$, with quotient $q_i\colon H^{(i)}\to H_2$, and the Zariski closure of $\tilde C_i$ in $\check X_g$ is $W_i=\gamma_iW$, of dimension $n_1$ by \eqref{eq:W}.

\emph{Retained parameters.} Let $U_i\subset O$ be the set of $\mathfrak m'\subset\Lie H^{(i)}_\C$ with $dq_i(\mathfrak m')=\Lie H_{2,\C}$, a locally closed algebraic subset. If $\tau\in\tilde C_i$ lies over $s$, then $M_s\subset H^{(i)}$, and $q_i(M_s)$ is the Mumford--Tate group of the image of the Hodge structure, which is $H_2$ as $x_2$ is Hodge generic in $S_2$; so $\mathfrak m_\tau\in U_i$ when $\mathfrak m_\tau\in O$.

\emph{Fibers.} Let $\mathfrak m'\in U_i$. Its group $P'$ lies in $H^{(i)}_\C$ and maps onto $H_{2,\C}$. Let $D'$ be a $P'$-orbit in $\Lambda_j(\mathfrak m')$ meeting $W_i$. It lies in $\gamma_i\check X_H$, and its projection to $\check X_2$ is $P'$-equivariant and surjective, as $H_2(\C)$ acts transitively on $\check X_2$; so its fibers have dimension $\delta_j-n_2$, and $D'\cap W_i$ lies in the fiber over $\tilde x_2$. Hence, for $\delta_j\le\dim S-2$,
\begin{equation}\label{eq:fiber}
\dim\bigl(\Lambda_j(\mathfrak m')\cap W_i\bigr)\le n_1-2.
\end{equation}
This is Orr's fiber computation \cite[proof of Lemma~3.7]{Orr21}, and the counting step below ends as his proof of \cite[Prop.~3.5(ii)]{Orr21}, here for a varying Lie algebra.

\emph{Definable sets.} Choose a Pl\"ucker coordinate $I_0$; on the real Grassmannian of $m$-dimensional subspaces of $\End(V_\R)$ where it is nonzero, the ratios $u_I/u_{I_0}$ are coordinates $y\in\R^{N_0}$. For $j$ with $\delta_j\le\dim S-2$, let $\mathcal Z_{i,I_0,j}$ be the set of $(y,\tau)$ with $\tau\in\mathcal Y_i$, $y$ the coordinates of a real subspace $\mathfrak m'$ with $\mathfrak m'_\C\in U_i$, and $(\mathfrak m'_\C,Z_\tau)\in O'_j$. It is definable in $\R_{\rm an,exp}$, as $Z_\tau$ is a semialgebraic function of $\tau$. A point $s$ counted in the proposition has a lift $\tau_s\in\mathcal Y_i$ for some $i$, and distinct points have distinct lifts. For some $I_0$ with $u_{I_0}\ne0$ and some $j$ with $\delta_j=\dim\langle s\rangle$, the pair $(y_s,\tau_s)$, $y_s$ the coordinates of $L_s\otimes\R$, lies in $\mathcal Z_{i,I_0,j}$. By \cref{lem:W}, $y_s$ is a rational point of height at most $c\,T$.

\emph{Counting.} Suppose that more than $c'(cT)^\varepsilon$ of the pairs $(y_s,\tau_s)$ lie in one $\mathcal Z=\mathcal Z_{i,I_0,j}$, with $c'$ the constant of \cite[Cor.~7.2]{HP16} for $\mathcal Z$, $k=1$ and $\varepsilon$. That corollary gives a continuous definable $\beta\colon[0,1]\to\mathcal Z$ whose first coordinate $y(t)$ is semialgebraic and whose second coordinate $\tau(t)$ is not constant. Let $B$ be the complex Zariski closure of the set of $\mathfrak m'_\C$ with coordinates $y(t)$; as the real Zariski closure of a semialgebraic arc has dimension at most $1$, $\dim B\le1$. The set of pairs $(\mathfrak m',F)$ with $\mathfrak m'\in B\cap U_i$ and $F\in\Lambda_j(\mathfrak m')\cap W_i$ is constructible, and by \eqref{eq:fiber} it has dimension at most $n_1-1$; so the Zariski closure $W'$ of its projection to $W_i$ has dimension at most $n_1-1$. For every $t$, $F_{\tau(t)}$ lies in $\Lambda_j(\mathfrak m'(t))\cap W_i$, so in $W'$. The path $\tau(t)$ is continuous and not constant, so $\tilde C_i$ meets $W'$ in uncountably many points. As $\tilde C_i$ is a connected complex curve, it lies in $W'$, and then so does its Zariski closure $W_i$, of dimension $n_1$. This is a contradiction. So each of the finitely many sets $\mathcal Z_{i,I_0,j}$ contains at most $c'(cT)^\varepsilon$ of the pairs $(y_s,\tau_s)$.
\end{proof}

\subsection{Consequences}\label{sec:consequences}

\begin{proof}[Proof of \cref{cor:equiv}]
If $\Sigma$ is finite, (ii) and (iii) hold with suitable constants. Assume (iii), let $s\in\Sigma$ and $d=[K(s):K]$. The $d$ conjugates of $s$ over $K$ lie in $\Sigma$ and have degree $d$, so $\Delta\le cd^\kappa$ at each of them. By \cref{thm:count} with $T=cd^\kappa$ and $\varepsilon=1/(2\kappa)$, $d\le c'(cd^\kappa)^{1/(2\kappa)}$, so $d$ is bounded, and then $\Sigma$ lies in the finite set of \cref{thm:count} for a fixed $T$. Assume (ii). By \cref{lem:heights}, $h_F(A_s)\le c\max(1,h(s))$, and $[\Q(s):\Q]\le[K:\Q][K(s):K]$, so \cref{thm:main} gives (iii).

For the last statement, replace $h$ by the height of a projective embedding of the closure of $C$ over $K$. This changes only $c$, as the two heights are bounded by affine functions of each other, and the new height is invariant under $\Gal(\Qbar/K)$. The points in question then form a $\Gal(\Qbar/K)$-stable set, as conjugation keeps the height, the degree and, by \cref{sec:conjugates}, the dimension of the special closure, and (ii)$\Rightarrow$(i) applies to it.
\end{proof}

\begin{proof}[Proof of \cref{cor:mult}]
Let $C$ be defined over a number field $K$, and let $\Sigma$ be the set of $s\in C(\Qbar)$ with $\End(A_s)\neq\Z$; it is $\Gal(\Qbar/K)$-stable and $\dim\langle s\rangle\le\dim\cA_g-2$ on it \cite[Prop.~1.7(ii)]{DO23}. As in \cite[\S6.B]{DOlgo}, after enlarging $K$ there are a smooth projective curve $\bar C'$ over $K$, a dense open $C'\subset\bar C'$ and a finite surjective morphism $\pi\colon C'\to C$ such that, for a Weil height $h'$ on $\bar C'$ attached to an ample line bundle, $h'(t)\le c\,[K(t):K]^{\kappa}$ at every $t$ with $\pi(t)\in\Sigma$ \cite[Thm.~6.5]{DOlgo}. The map $\pi$ extends to a finite morphism from $\bar C'$ to the closure of $C$, and the pullback of an ample line bundle is ample, so $h(\pi(t))\le a\,h'(t)+b$. As $[K(t):K]\le n_\pi[K(\pi(t)):K]$, with $n_\pi$ the largest number of points in a geometric fiber of $\pi$, (ii) of \cref{cor:equiv} holds on $\Sigma$, and $\Sigma$ is finite.
\end{proof}

The finiteness of Papas's strongly exceptional points stated after \cref{cor:mult} is proved in the same way, with the curve and semiabelian scheme of \cite[Lemma~7.1]{Pap24}, to which \cite[Thm.~1.2]{Pap24} applies as the toric rank $h$ is at least $2$ and $C$ lies in no proper special subvariety, in place of \cite[\S6.B, Thm.~6.5]{DOlgo}. A point strongly exceptional in his sense \cite[Def.~7.1]{Pap24} has $\End(A_s)\neq\Z$: at a preimage, condition (ii) of \cite[Def.~4.4]{Pap24} fails when $\End(A_s)=\Z$, as $\Q$ embeds in every matrix algebra over $\Q$. So $\dim\langle s\rangle\le\dim\cA_g-2$ at these points, and they form a $\Gal(\Qbar/K)$-stable set once $K$ contains a field of definition of the data of \cite[Lemma~7.1]{Pap24}, as conjugation preserves the conditions of \cite[Def.~4.4]{Pap24}.

\section{A special coordinate}\label{sec:cmh}

This section proves \cref{thm:cmh}. The special coordinate supplies, through Pila, Shankar and Tsimerman's height bound and Binyamini, Schmidt and Yafaev's Galois bound, a height bound for the points, and \cref{cor:equiv} turns it into finiteness. For $S=Y(1)^n$ this is Habegger and Pila's argument \cite[Lemma~4.4, Prop.~5.2]{HP12}, with \cite[Thm.~1.2]{PST} in place of their Lemma~4.3 and \cite[Thm.~1]{BSY} in place of Siegel's lower bound for class numbers.

Let $S$, $C$, $K$ and $h$ be as in \cref{sec:intro-count}, and let $H^{\rm ad}=\prod_wH_w$ be the decomposition into $\Q$-simple factors. For a factor $H_w$, the morphism of Shimura data $(H,X_H)\to(H_w,X_w)$ induces, after shrinking the level of $S$, a morphism $S\to S_w$ to a connected Shimura variety of $H_w$, defined over a number field \cite[\S2]{OrrGal}; we enlarge $K$ so that this morphism is defined over $K$ and $K$ contains the field $F$ over which the canonical model of $S_w$ is defined. As in \cref{sec:product}, shrinking the level replaces $S$ and $C$ by components of their preimages and changes neither $\Delta$ nor special closures. We also enlarge $K$ so that the finite map $\pi$ from the new curve to the old one is defined over $K$, and give the new curve the height $h\circ\pi$. As $\pi$ has finite fibers, commutes with $\Gal(\Qbar/K)$ and satisfies $[K(t):K]\le n_\pi[K(\pi(t)):K]$ for $t$ on the new curve, with $n_\pi$ as in the proof of \cref{cor:mult}, \cref{cor:equiv} holds for the new curve, and we keep the names $S$, $C$ and $h$. A point $y\in S_w$ is special when its Mumford--Tate group is a torus $T_y$; let $E_y$ be the splitting field of $T_y$ and $M_y$ the index of $K_w\cap T_y(\mathbb A_f)$ in the maximal compact subgroup of $T_y(\mathbb A_f)$, $K_w$ the level, and put $\Delta_w(y)=M_y\,|\disc E_y|$.

\begin{proof}[Proof of \cref{thm:cmh}]
Let $\Sigma$ be the set of $s\in C$ whose image $s_w$ is special and with $\dim\langle s\rangle\le\dim S-2$. Special points are algebraic and $C\to S_w$, which is defined over $K$ and not constant, has finite fibers, so $\Sigma\subset C(\Qbar)$, and $\Sigma$ is $\Gal(\Qbar/K)$-stable: $\sigma\in\Gal(\Qbar/K)$ preserves $\dim\langle s\rangle$ by \cref{sec:conjugates}, and $\sigma(s)_w=\sigma(s_w)$ is special by \cite[Thm.~5.1]{OrrGal} applied to the canonical model of the Shimura variety of $S_w$, as $K\supset F$ contains its reflex field.

Let $\bar C$ be the smooth projective model of the normalization of $C$ and $f\colon\bar C\to\bar S_w$ the extension of $C\to S_w$ to the Baily--Borel compactification. It is finite onto its image, as the image of $C$ is a curve. For an ample line bundle $\mathcal L$ on $\bar S_w$, $f^*\mathcal L$ has positive degree, so a power of it is at least any fixed line bundle in degree, and
\[
h(s)\le a\,h_{\mathcal L}(s_w)+b\qquad(s\in C(\Qbar)).
\]
By Pila, Shankar and Tsimerman \cite[Thm.~1.2]{PST}, for every $\eta>0$ there is $c_\eta$ with $h_{\mathcal L}(y)\le c_\eta\Delta_w(y)^\eta$ for every special point $y$ of $S_w$. This is the hypothesis of Binyamini, Schmidt and Yafaev's theorem \cite[Thm.~1]{BSY}, whose discriminant is $\Delta_w$. The reciprocity argument in the proof of \cite[Prop.~6]{BSY} gives equal degrees over $F\cdot E_y$, which has degree at most $|\GL_r(\F_3)|$ over $F$ with $r=\dim T_y$; this changes only the constant of \cite[Thm.~1]{BSY}. With $F\subset K$ as above, their theorem gives $c,\delta>0$ with $[F(y):F]\ge c\,\Delta_w(y)^\delta$ for special $y$, and so $[K(y):K]\ge[F(y):F]/[K:F]\ge c\,[K:F]^{-1}\Delta_w(y)^\delta$. For $s\in\Sigma$, $K(s_w)\subset K(s)$, so
\[
h(s)\le a\,c_\eta\Delta_w(s_w)^\eta+b\le c'\,[K(s):K]^{\eta/\delta}+b.
\]
So $\Sigma$ satisfies (ii) of \cref{cor:equiv}, and it is finite.
\end{proof}

The proof uses the codimension only through \cref{cor:equiv}; the height bound holds at every point of $C$ with special image in $S_w$.

\appendix

\section{Defining tensors}\label{sec:U1}

This appendix shows that on $\cA_g$ the period domain of every point $s$ is defined, in the sense of \cite[Def.~1.9]{Urb25}, by an integral tensor of size polynomial in $\Delta(s)$ (\cref{lem:U1}). At the end we deduce \cref{thm:count} from Urbanik's theorem when the adjoint group of $H$ is $\Q$-simple (\cref{sec:intro-count}).

Let $s\in\cA_g(\C)$. Fix a Siegel set $\mathfrak S$ such that the $\Sp_{2g}(\Z)$-translates of $\mathfrak F=\mathfrak S\tau_0$ cover $\mathcal H_g$, choose a lift $\tau$ of $s$ in $\mathfrak F$, and identify $(\Lambda_s,\psi_s)$ with $(V_\Z,\psi)$ by the frame of $\tau$, as in \cref{sec:parameter}. Then $V_s=V_\Q$, $\End(\Lambda_s)=\End(V_\Z)$, and \cref{lem:W} applies to $\tau$ with a constant $c_1$ independent of $s$. Let $h_s$ be the Hodge structure of $s$ and $\mathbb U\subset\C^\times$ the unit circle. The \emph{Hodge group} $\operatorname{Hg}_s$ is the smallest algebraic subgroup of $\GL(V_\Q)$ defined over $\Q$ whose real points contain $h_s(\mathbb U)$; it is the special Mumford--Tate group of \cite[\S0.1]{Urb25}, and the period domain of $s$ is $\operatorname{Hg}_s(\R)\cdot h_s$ \cite[Def.~1.7]{Urb25}. The group $\operatorname{Hg}_s$ is connected and reductive \cite[proof of Prop.~3.6]{Del82}, it lies in $\Sp(V_\Q,\psi)$, as $h_s(\mathbb U)$ preserves $\psi$, and it contains $h_s(-1)=-1$. As $M_s$ contains the scalars and $\operatorname{Hg}_s$, and $h_s(\C^\times)\subset\R^\times\cdot h_s(\mathbb U)$, $M_s=\mathbf G_m\cdot\operatorname{Hg}_s$, so $\Lie M_s=\Lie\operatorname{Hg}_s\oplus\Q\cdot1$ with $\Lie\operatorname{Hg}_s$ trace-free.

For $a\ge1$ let $\psi_a$ be the bilinear form on $V_\Q^{\otimes a}$ with $\psi_a(x_1\otimes\dots\otimes x_a,y_1\otimes\dots\otimes y_a)=\prod_i\psi(x_i,y_i)$, and $Q$ the orthogonal sum of the $\psi_a$ on $\bigoplus_aV_\Q^{\otimes a}$, the form that $\psi$ induces there. In the basis of $V_\Z^{\otimes a}$ formed by the tensor products of $e_1,\dots,f_1$, the Gram matrix of $\psi_a$ is the $a$-th tensor power of that of $\psi$, a signed permutation matrix of size $N_a=(2g)^a$. Let $\mathcal I_a(s)=(V_\Q^{\otimes a})^{\operatorname{Hg}_s}$. As $-1\in\operatorname{Hg}_s$ acts on $V_\Q^{\otimes a}$ by $(-1)^a$, $\mathcal I_a(s)=0$ for odd $a$.

\begin{lemma}\label{lem:deg}
There is $r(g)\ge2$ such that for every $s\in\cA_g(\C)$ the group $\operatorname{Hg}_s$ is the subgroup of $\GL(V_\Q)$ that fixes $\mathcal I_a(s)$ pointwise for every $a\le r(g)$, and also the subgroup of $\Sp(V_\Q,\psi)$ that does so.
\end{lemma}

\begin{proof}
Deligne's criterion \cite[Prop.~3.1(c)]{Del82}, for the reductive group $\Sp(V_\Q,\psi)$, its faithful representation $V_\Q$ and the reductive subgroup $\operatorname{Hg}_s$, says that $\operatorname{Hg}_s$ is the subgroup of $\Sp(V_\Q,\psi)$ fixing every tensor that $\operatorname{Hg}_s$ fixes in the tensor products of copies of $V_\Q$ and $V_\Q^\vee$. As $\psi$ identifies $V_\Q$ with $V_\Q^\vee$ compatibly with $\Sp(V_\Q,\psi)$, these spaces are the $V_\Q^{\otimes a}$, and $\operatorname{Hg}_s$ is the subgroup of $\Sp(V_\Q,\psi)$ fixing every $\mathcal I_a(s)$ pointwise.

For $r\ge1$ let $G_r(s)\subset\Sp(V_\Q,\psi)$ be the subgroup fixing $\mathcal I_a(s)$ pointwise for all $a\le r$. These form a descending chain of algebraic subgroups with intersection $\operatorname{Hg}_s$, so, the Zariski topology being noetherian, $G_r(s)=\operatorname{Hg}_s$ for all $r$ at least some $r_0(s)$, which we take least. Invariants commute with extension of scalars to $\C$. If $x\in\Sp(V_\C,\psi)$ conjugates $\operatorname{Hg}_{s,\C}$ to $\operatorname{Hg}_{s',\C}$, then $x^{\otimes a}$ maps $\mathcal I_a(s)\otimes\C$ onto $\mathcal I_a(s')\otimes\C$ and $x$ conjugates $G_r(s)_\C$ to $G_r(s')_\C$; so $r_0(s)$ depends only on the $\Sp(V_\C,\psi)$-class of $\operatorname{Hg}_{s,\C}$, which is determined by that of $M_{s,\C}$. By \cref{lem:types} there are finitely many such classes, and we let $r(g)\ge2$ be at least every $r_0(s)$. Finally, the element of $V_\Q^{\otimes2}$ that corresponds to $\psi$ under $V_\Q\cong V_\Q^\vee$ is fixed by $\Sp(V_\Q,\psi)$, so it lies in $\mathcal I_2(s)$, and every element of $\GL(V_\Q)$ fixing it preserves $\psi$.
\end{proof}

\begin{lemma}\label{lem:U1}
Let $R(g)=r(g)\sum_{a=1}^{r(g)}(2g)^a$, with $r(g)$ as in \cref{lem:deg}. There are $c,\kappa>0$ depending only on $g$ such that every $s\in\cA_g(\C)$ has an integral tensor $t\in\bigoplus_{a\le R(g)}\Lambda_s^{\otimes a}$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{it:U1-stab} The stabilizer of $t$ in $\GL(V_\Q)$, hence in every algebraic subgroup of $\GL(V_\Q)$ containing $\operatorname{Hg}_s$, is $\operatorname{Hg}_s$, which is the Hodge group of a very general point of $\operatorname{Hg}_s(\R)\cdot h_s$. So $t$ defines the period domain of $s$ in the sense of \cite[Def.~1.9]{Urb25}.
\item\label{it:U1-size} $Q(t,t)\le c\,\Delta(s)^{\kappa}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{A basis of bounded size.} Let $b_1,\dots,b_m$ be a $\Z$-basis of $L_s$, and $B$ the $m\times(2g)^2$ integer matrix of their coordinates in the basis $(E_{kl})$. For an $m$-element set $I$ of index pairs, the coordinate $u_I$ of \cref{lem:W} is $\det B_I$, where $B_I$ is formed by the columns in $I$. Choose $I_0$ with $u_{I_0}\ne0$, and let $Y_1,\dots,Y_m$ be the rows of $\operatorname{adj}(B_{I_0})B$. As $\operatorname{adj}(B_{I_0})$ is an integer matrix, they lie in $L_s$, and they are linearly independent, as their columns in $I_0$ form $u_{I_0}$ times the identity. By Cramer's rule each entry of $\operatorname{adj}(B_{I_0})B$ is the determinant of $B_{I_0}$ with one column replaced by a column of $B$, so it is $0$ or $\pm u_I$ for some $I$; by \cref{lem:W} the entries of the $Y_k$ are integers of absolute value at most $c_1\Delta(s)$. The matrices $Z_k=2g\,Y_k-\Tr(Y_k)$ are integral, trace-free, and lie in $\Lie M_s$, which contains the scalars, so they lie in $\Lie\operatorname{Hg}_s$; they span it, as the $Y_k$ span $\Lie M_s$. Their entries have absolute value at most $4gc_1\Delta(s)$.

\emph{Invariant tensors.} Let $a\le r(g)$ be even and $N=N_a$. For $X\in\End(V_\Q)$ let $X^{(a)}=\sum_{i=1}^a1\otimes\dots\otimes X\otimes\dots\otimes1$, with $X$ in the $i$-th place; each of its entries in the tensor basis is a sum of at most $a$ entries of $X$. As $\operatorname{Hg}_s$ is connected, $\mathcal I_a(s)$ is the subspace killed by $\Lie\operatorname{Hg}_s$, that is, the kernel of the integer matrix $\mathcal M$ obtained by stacking $Z_1^{(a)},\dots,Z_m^{(a)}$. Its entries have absolute value at most $c_2\Delta(s)$, with $c_2=\max(1,4gac_1)$. Let $\nu$ be its rank, choose $\nu$ rows of $\mathcal M$ spanning its row space, forming a matrix $\mathcal M'$, and a set $P$ of $\nu$ columns with $\mu=\det\mathcal M'_P\ne0$. For each column $j\notin P$ let $t^{(j)}$ have $j$-th coordinate $\mu$, coordinate $0$ at the other columns outside $P$, and coordinates $-\operatorname{adj}(\mathcal M'_P)\mathcal M'_j$ at the columns in $P$, where $\mathcal M'_j$ is the $j$-th column. Then $\mathcal M't^{(j)}=-\mu\mathcal M'_j+\mu\mathcal M'_j=0$, so $t^{(j)}\in\mathcal I_a(s)\cap V_\Z^{\otimes a}$. These $N-\nu=\dim\mathcal I_a(s)$ vectors are linearly independent, as each has a nonzero coordinate at its own column outside $P$, so they form a basis of $\mathcal I_a(s)$. By Cramer's rule each coordinate is a $\nu\times\nu$ minor of $\mathcal M'$, up to sign, so by Hadamard's inequality its absolute value is at most $N^{N/2}(c_2\Delta(s))^N$.

\emph{Their size.} As the Gram matrix of $\psi_a$ is a signed permutation matrix, $|\psi_a(x,x)|\le N\max_I|x_I|^2$ for $x\in V_\Z^{\otimes a}$. Let $J=h_s(i)\in\operatorname{Hg}_s(\R)$. The form $(x,y)\mapsto\psi(x,Jy)$ is $\pm$ the Hodge metric, so it is definite, and as $a$ is even, $(x,y)\mapsto\psi_a(x,J^{\otimes a}y)$ is positive definite on $V_\R^{\otimes a}$. For $x\in\mathcal I_a(s)$, $J^{\otimes a}x=x$, so $\psi_a(x,x)>0$ when $x\ne0$. As $\psi_a(t^{(j)},t^{(j)})$ is an integer,
\[
1\le\psi_a(t^{(j)},t^{(j)})\le N^{N+1}(c_2\Delta(s))^{2N}.
\]

\emph{One tensor.} List the $t^{(j)}$, for all even $a\le r(g)$, as $t_1,\dots,t_p$, of degrees $a_1,\dots,a_p$; as there are $\dim\mathcal I_a(s)\le N_a$ of degree $a$, $p\le\sum_{a=1}^{r(g)}(2g)^a$, and $p\ge1$, as $\mathcal I_2(s)\ne0$. Put $T_j=t_j\otimes t_{j-1}\otimes\dots\otimes t_1$ and $t=(T_1,\dots,T_p)$. The degrees $a_1+\dots+a_j$ of the $T_j$ are distinct and at most $pr(g)\le R(g)$, so $t\in\bigoplus_{a\le R(g)}\Lambda_s^{\otimes a}$, and an element $x$ of $\GL(V_\C)$ fixes $t$ if and only if it fixes every $T_j$. If $x$ fixes $t_1,\dots,t_{j-1}$, then $xT_j=xt_j\otimes T_{j-1}$, and $T_{j-1}\ne0$, so $x$ fixes $T_j$ if and only if it fixes $t_j$. By induction on $j$, $x$ fixes $t$ if and only if it fixes every $t_j$, that is, every $\mathcal I_a(s)$ with $a\le r(g)$ pointwise. By \cref{lem:deg} the stabilizer of $t$ in $\GL(V_\Q)$, and in $\Sp(V_\Q,\psi)$, is $\operatorname{Hg}_s$. Since $\psi_{a+b}(x\otimes y,x'\otimes y')=\psi_a(x,x')\psi_b(y,y')$ and every factor below is at least $1$,
\[
Q(t,t)=\sum_{j=1}^p\prod_{i\le j}\psi_{a_i}(t_i,t_i)\le p\prod_{i=1}^p\psi_{a_i}(t_i,t_i)\le c\,\Delta(s)^\kappa,\qquad\kappa=2\sum_{\substack{a\le r(g)\\ a\text{ even}}}(2g)^{2a},
\]
with $c$ depending only on $g$. This proves \labelcref{it:U1-size}.

\emph{The very general point.} For $y\in\operatorname{Hg}_s(\R)$ the Hodge group of $y\cdot h_s=yh_sy^{-1}$ lies in $\operatorname{Hg}_s$, and it lies in a proper algebraic subgroup $H'\subset\operatorname{Hg}_s$ over $\Q$ exactly when $\operatorname{Ad}(y)$ maps the Lie algebra of $h_s(\mathbb U)$ into $\Lie H'\otimes\R$. This real-algebraic condition fails at $y=1$, and every nonempty open subset of $\operatorname{Hg}_s(\R)$ is Zariski dense in the connected group $\operatorname{Hg}_s$. So the condition holds on a closed nowhere dense subset of $\operatorname{Hg}_s(\R)$, a union of fibers of the open map $y\mapsto y\cdot h_s$. As there are countably many $H'$, a very general point of $\operatorname{Hg}_s(\R)\cdot h_s$ has Hodge group $\operatorname{Hg}_s$, the stabilizer of $t$, which proves \labelcref{it:U1-stab}.
\end{proof}

Now let $S$, $C$ and $H$ be as in \cref{thm:count}, and assume that the adjoint group of $H$ is $\Q$-simple. We apply \cite[Thm.~1.10]{Urb25} to the variation that the abelian scheme gives on the smooth locus of a component of the preimage of $C$ at a level $N\ge3$, which changes the count by a bounded factor and finitely many points; this curve is Urbanik's $S$. As $C$ lies in no proper special subvariety of $S$, the generic Mumford--Tate group of the variation is $H$, and its period domain $D$ is that of $S$. Let $s$ have $\dim\langle s\rangle\le\dim S-2$, let $t$ be as in \cref{lem:U1}, and let $D_s=\operatorname{Hg}_s(\R)\cdot h_s$, of dimension $\dim\langle s\rangle$. As $\operatorname{Hg}_s$, the stabilizer of $t$, is a proper subgroup of the Hodge group at a very general point of the curve, $\{s\}$ is a component of the Hodge locus of $t$ and of the preimage of $D_s$ under the period map, both proper subsets of the curve. It is atypical, and atypical for $D_s$ \cite[Defs.~1.2, 1.8]{Urb25}, as its codimension $1$ in the curve is less than $\dim S-\dim\langle s\rangle$, the codimension of $D_s$ in $D$. On a curve every strict special subvariety is a point, so $\{s\}$ is maximal among the atypical special subvarieties and among the strict ones, and it has period dimension zero. By \cref{lem:U1}, if $\Delta(s)\le T$ it lies in Urbanik's set $\mathcal A^0_{\rm iso}(R(g),q)$ with $q=\lceil c\,T^{\kappa}\rceil$ \cite[\S1.3]{Urb25}, and his theorem with $\varepsilon/\kappa$ in place of $\varepsilon$ gives \cref{thm:count}.

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code and OpenAI's GPT-6.2 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result. The system also searched the literature and checked the citations against reliable sources. The author read the paper and takes full responsibility for all of the paper's contents.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}